\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\hypersetup{pdftitle={The digits of e and finite automata},pdfauthor={Sayed Barez}}
\title{The digits of \(e\) and finite automata}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a proposed answer to Adamczewski's question of whether the decimal
digits of \(e\) can be generated by a finite automaton. The argument
applies to every integer output base \(b\ge2\) and to every
\(e^\rho\) with nonzero rational \(\rho\). It gives unbounded
normalized subword complexity \(p_b(n)/n\), with divergence outside a
set of logarithmic density zero. Weighted Pad\'e approximation for
repeated exponential scalings gives a rational-subspace constraint
at infinity. On bounded windows of separated logarithmic heights,
finite-place divisibility and Faltings' product theorem then rule out
the required digit repetitions. The appendix gives a proposed subspace
theorem over the field of rational broad \(E\)-values. It implies that
every irrational automatic real number is transcendental over the
full field of broad \(E\)-values, and hence over \(\Q(e)\).
In particular \(e\) and the Thue--Morse constant are algebraically
independent. A separate application to simultaneous approximation
shows that \(e\) is algebraically independent of each Roy extremal
number. More generally, a transcendental real with uniform
simultaneous exponent \(\widehat\lambda_2>1/2\) is transcendental
over the field of broad \(E\)-values.
\end{abstract}

\section{Statement}

For a real number \(\xi\) and an integer \(b\ge2\), write
\(p_b(n,\xi)\) for the number of distinct length-\(n\) words in the
base-\(b\) fractional digits of \(\xi\). Adamczewski proved that
\(p_b(n,e)-n\) tends to infinity, and asked whether a finite automaton
can generate the decimal expansion of \(e\)
\cite[Corollary 2 and Remark 8]{adam}. We use the convention that the
automaton reads the index in a fixed integer input base \(k\ge2\)
and outputs the corresponding digit.

\begin{theorem}\label{thm:main}
Let \(\rho\in\Q\setminus\{0\}\) and \(b\ge2\) be an integer.
For \(\xi=e^\rho\), the ratio \(p_b(n,\xi)/n\) tends to infinity
off a set of logarithmic density zero. In particular, the
base-\(b\) digit sequence of \(\xi\) is not automatic in any
integer input base.
\end{theorem}

For a set \(D\subseteq\Z_{\ge1}\), logarithmic density zero means
\(\sum_{n\le X,\ n\in D}n^{-1}=o(\log X)\). The proof works with
repeated blocks at a prescribed linear distance from the start of
the word, as in the Diophantine approach of Adamczewski and
Bugeaud \cite{ab}. Here the coefficient at the real place is
transcendental. The proof constructs its box estimate by
Pad\'e approximation and combines it with an auxiliary polynomial
on a product of projective spaces.

\section{A real box estimate for exponential scalings}

\begin{lemma}\label{lem:box}
Let \(A=C\diag(e^{\lambda_i})\), with \(C\in\GL_k(\Q)\) and
\(\lambda_i\in\Q\), allowing repetitions. For fixed real
\(\beta_1,\ldots,\beta_k\) with \(\sum_j\beta_j<0\), all \(x\in\Z^k\)
satisfying
\[
                 \abs{(Ax)_j}\le e^{\beta_j T}\quad(1\le j\le k)
\]
for some sufficiently large \(T\) lie in one fixed proper rational
subspace. The conclusion also holds after any fixed invertible
real diagonal row scaling of \(A\).
\end{lemma}

\begin{proof}
Write \(B=A^{-t}=D\diag(e^{\sigma_i})\), where
\(D=C^{-t}\) and \(\sigma_i=-\lambda_i\). Put
\(\bar\beta=k^{-1}\sum_j\beta_j\) and choose \(c>0\) so large
that \(a_j=1+(\beta_j-\bar\beta)/c>0\) for each \(j\).
Then \(\sum_j a_j=k\). We will show that for any \(\delta>0\)
there is a fixed nonzero rational subspace spanned, for every
large \(Q\), by integer vectors \(y\) with
\begin{equation}\label{eq:dual}
                     \abs{(By)_j}\le Q^{1-a_j+\delta}.
\end{equation}
Take \(Q=e^{cT}\) and \(c\delta<-\bar\beta\).
The integer \(x^t y=(Ax)^t(By)\) has absolute value at most
\(k e^{(\bar\beta+c\delta)T}<1\), so the orthogonal complement
of the fixed subspace gives the desired exceptional subspace.
Diagonal row factors are absorbed by increasing all \(\beta_j\)
slightly while retaining a negative sum.

Partition the coordinates into blocks on which \(\sigma_i\) is
constant. Call a rational subspace split if it is the direct sum
of its intersections with these blocks. For a nonzero split
plane \(S\), let \(w(S)\) be the maximum of the sums of weights
\(a_j\) over bases of \(S^*\) selected from the rows of \(D|_S\).
Choose \(S\) minimizing \(w(S)/\dim S\), breaking ties by
smallest dimension, and write \(t=\dim S\). These ratios belong
to a finite set and the full space has ratio one. Choose a
positive \(\kappa<t/w(S)\) arbitrarily close to \(t/w(S)\)
and larger than \(\dim U/w(U)\) for every nonzero proper split
subspace \(U\subset S\).

Choose an integral basis matrix \(C'\) for \(S\) over \(\Q\),
with each column inside a single block. Let \(\tau_i\) denote
the exponent on column \(i\). Define
\(\Psi(z)=DC'\diag(e^{\tau_i z})\), so \(\Psi(1)=BC'\).
Scan the rows of \(DC'\) in decreasing order of their weights
and retain each row which increases rank. This basis has
weight \(w(S)\), since its count on each initial segment
equals the rank of that segment. Each omitted row of
\(\Psi(z)\) is a constant combination of earlier retained rows.

For each large integer \(M\), choose a nonzero polynomial column
\[
 P_i(z)=\sum_{\ell<M}p_{i\ell}\frac{z^\ell}{\ell!},
 \qquad p_{i\ell}\in\Z,\qquad \max_{i,\ell}\abs{p_{i\ell}}\le e^{O(M)},
\]
such that \((\Psi P)_j\) vanishes through order
\(J_j-1\) at zero, where \(J_j=\lfloor\kappa a_j M\rfloor\).
Impose these conditions on the retained rows only. They give
at most \(\kappa w(S) M\) equations in \(tM\) variables, with
a positive proportional excess of variables. The entries are
fixed rational multiples of binomials times powers of the
\(\tau_i\), at indices \(O(M)\). After a common denominator
is cleared, all coefficients are \(e^{O(M)}\).
The integer pigeonhole principle on a box of side \(e^{C_0M}\)
for sufficiently large \(C_0\) produces the required solution
by subtracting two vectors with the same image.
The retained rows imply the orders for the omitted rows.
With \(Z=M^M\), the factorial-basis product and Stirling's
formula give
\begin{equation}\label{eq:taylor}
                    \sup_{\abs z\le2}\abs{(\Psi P)_j(z)}
                           \le Z^{-\kappa a_j+o(1)}.
\end{equation}
Indeed the normalized coefficient at index \(h\) is bounded
by \(e^{O(M+h)}\) by binomial convolution, and the Taylor
sum starts at \(h=J_j\).

Let \(U\) be the direct sum of the spans of the coefficient
columns of \(P\) projected onto each equal-exponent block.
In a rational basis of this plane adapted to the blocks,
the component polynomials within each block are linearly
independent. After multiplying by their exponentials, all
these functions are linearly independent over \(\C\).
Indeed in a relation the terms with the largest real
exponent have polynomial sum tending to zero along the
positive real axis after dividing by their exponential.
That polynomial is zero, and descending through the
exponents proves the claim.
In these coordinates let \(u=\dim U\) and set
\(P_s=(d/dz+\diag(\tau_i))^s P\), with exponents restricted
to the basis of \(U\). Then
\(W=\det(P_0,\ldots,P_{u-1})\ne0\), by the Wronskian
criterion for analytic functions, and \(\deg W\le u(M-1)\).
One proof of the criterion is to take constant linear
combinations with distinct orders at zero. The leading
Wronskian coefficient is a nonzero Vandermonde determinant
in these orders times the leading coefficients.
The exponential row factors are units in the analytic
local ring at zero.

Apply a row basis of \(\Psi|_U\) of weight \(w(U)\) to the
determinant. Its determinant is a unit at zero. The entries
are derivatives of \((\Psi P)_j\) of order at most \(u-1\),
so \(\ord_0 W\ge\kappa w(U) M-u^2\).
The degree bound excludes all proper \(U\) for large \(M\)
by the choice of \(\kappa\) and the finite list of possible
weights. Thus \(U=S\). In the fixed coordinates
\[
              k_0:=\ord_1 W\le(t-\kappa w(S))M+t^2.
\]
Differentiating a determinant of these columns advances one
column at a time and subtracts a fixed trace multiple of
the determinant. Hence \(W^{(k_0)}(1)\ne0\) implies that
the \(P_s(1)\) for \(0\le s\le t-1+k_0\) span \(\Q^t\).

Let \(L_0\) be a positive integer clearing the \(\tau_i\).
The integer vectors \(y_s=(M-1)!\,L_0^s C'P_s(1)\) span \(S\).
By \eqref{eq:taylor} and Cauchy's estimate on the circle
of radius one about \(1\),
\[
                  \abs{(By_s)_j}
        \le Z^{1-\kappa a_j+t-\kappa w(S)+o(1)}.
\]
Here \(s!\) contributes at most
\((t-\kappa w(S))M\log M+O(M+\log M)\) to the logarithm.
As \(\kappa\) approaches \(t/w(S)\ge1\) the exponent is
at most \(1-a_j+\delta/2\) for large \(M\).
Finally for \(M^M\le Q<(M+1)^{M+1}\) use the preceding
scale, absorbing the change into the remaining slack
because the ratio of consecutive logarithms tends to one.
This proves \eqref{eq:dual}.
\end{proof}

\section{A product estimate at separated scales}

\begin{proposition}\label{prop:scales}
Fix \(r\ge2\), a finite set \(\mathcal S\) of primes, an
invertible real matrix \(A_\infty\) of the form in
Lemma~\ref{lem:box} with diagonal row scaling allowed, and
\(\epsilon>0\). Use coordinate forms at each finite place
and put
\[
 \Pi(x)=\prod_{j=1}^r\abs{(A_\infty x)_j}
                     \prod_{p\in\mathcal S}\prod_{j=1}^r\abs{x_j}_p,
                      \qquad \abs p_p=p^{-1}.
\]
There are \(m\ge2\) and \(R>1\) such that for each fixed \(B>1\)
there is a proper closed algebraic subset \(Z_B\subset
\mathbb P^{r-1}_{\overline{\Q}}\) and a threshold \(H_B\)
with the following property. If
\[
 h_1\ge H_B,\qquad h_{i+1}\ge R h_i,\qquad h_m\le B h_1,
 \qquad
 0\ne x_i\in\Z^r,\quad \norm{x_i}_\infty\le e^{h_i},
 \quad \Pi(x_i)\le e^{-\epsilon h_i},
\]
then at least one \([x_i]\) belongs to \(Z_B\).
\end{proposition}

\begin{proof}
Let \(\mathcal V=\mathcal S\cup\{\infty\}\) and \(s=\#\mathcal V\).
For each place choose logarithmic bounds \(a_{ivj}\) for
the \(r\) values, normalized by \(h_i\). The actual logarithms
are at most \(2\) for large \(h_i\). Truncate from below at
\(-2rs-2\epsilon-1\), then round upward on a fixed mesh of
step at most \(\epsilon/(2rs)\). Zero values are allowed,
with initial logarithm \(-\infty\). The bounds obtained satisfy
\[
               \abs{(A_v x_i)_j}_v\le e^{a_{ivj}h_i},
        \qquad \sum_{v,j}a_{ivj}\le-\epsilon/2,\qquad
                        \abs{a_{ivj}}\le C,
\]
where \(A_p=I\) for finite \(p\). The sum bound follows even
if a term is truncated from below, since that single
truncated term dominates the possible positive contributions.
All arrays range over a fixed finite set.

Fix \(0<\delta<\min(1,\epsilon/(40rs))\).
Take \(m\) sufficiently large as specified below, then put
\(D=m(r-1)\), \(\eta=1/(2(D+1))\) and
\(R>2(mD/\eta)^D\). For fixed \(B\) put \(T=B h_1\)
and \(d_i=\lceil T/h_i\rceil\), so \(1\le d_i h_i/T\le2\)
and \(d_i/d_{i+1}\ge R/2\). Round \(d_i h_i/T\) downward to
\(b_i\) on a mesh in \([1,2]\) containing \(1\), with
step at most \(\delta/C\).
There are finitely many such \(d_i,b_i\) at fixed \(B\).
Fix one choice together with the array above for the remainder
of the construction.

In the space of polynomials separately homogeneous of degree
\(d_i\) in the block \(X_i\) of \(r\) variables, use at each
place the basis \(\prod_{i,j}(A_v X_i)_j^{u_{ij}}\) with
\(\sum_j u_{ij}=d_i\). Its cardinality \(N\) is the same
at all places. An index \(u\) has weight
\[
                 w_v(u)=\sum_i \frac{b_i}{d_i}\sum_j a_{ivj}u_{ij},
       \qquad \mu_v=\sum_i\frac{b_i}{r}\sum_j a_{ivj}.
\]
Under uniform counting of indices, blocks are independent and
the displayed \(\mu_v\) is the mean by symmetry.
Each block summand has absolute value at most \(2C\).
The proportion for which \(w_v>\mu_v+\delta m\) is therefore
at most \(4C^2/(\delta^2m)\) by Chebyshev's inequality.
We call these indices exceptional at \(v\).

Require all exceptional coefficients at finite places to
vanish. These conditions select a coordinate subspace, since
\(A_p=I\). Let \(F_1,\ldots,F_k\) be its ordinary monomial basis.
On the real coefficient space in this basis, impose the further
vanishings at infinity. The dimension of the solution space is
\(l\ge(1-\gamma)N\), with \(\gamma=4C^2s/(\delta^2m)\).
The relevant matrix for these constraints has rational
coefficients after column scaling. In detail, write
\(A_\infty=D_1 C_1\diag(e^{\rho_j})\), with \(D_1\) real
diagonal, \(C_1\) rational invertible and \(\rho_j\in\Q\).
Substituting \(X_i=A_\infty^{-1}Y_i\) shows that the matrix of
coefficients for selected rows is rational after removing
nonzero row factors and dividing the column indexed by \(u\)
by \(e^{-\sum_{i,j}u_{ij}\rho_j}\).
Choose a basis of the rational kernel, extend to a rational basis
of the whole coordinate subspace of dimension \(k\), and restore
the inverse column scaling. This gives an invertible matrix
\(A\) of the form in Lemma~\ref{lem:box}, with the first
\(l\) rows giving coefficient vectors of polynomials satisfying
all the vanishings. This matrix is fixed for the discrete data.

For each ordinary partial derivative \(\partial^\nu\) with
\(\sum_i\abs{\nu_i}/d_i\le1\), let \(y_\nu\in\Z^k\) be its vector
of evaluations on \((x_1,\ldots,x_m)\) for the \(F_j\)'s.
In a basis at one place, the upper logarithm of a surviving
monomial is at most \((\mu_v+2\delta m)T\) before differentiation.
One \(\delta m\) pays for rounding \(b_i\) and the other for
excluding the exceptional indices. Removing at most \(\abs{\nu_i}\)
factors from block \(i\) adds at most \(C\sum_i h_i\abs{\nu_i}
\le2CT\). This bound uses the remaining powers directly, so
zero form values cause no division. Factors from coefficients,
derivatives and finite sums are fixed independently of \(T\).
For \(m\ge2C/\delta\) and large \(T\) it follows that, with
\(U_v=\mu_v+4\delta m\),
\begin{equation}\label{eq:estimated-vectors}
       \norm{y_\nu}_p\le e^{U_p T},\qquad
       \abs{(Ay_\nu)_j}\le e^{U_\infty T}\quad(j\le l).
\end{equation}
For \(j>l\) the real bound holds with \(4Cm\) in place of
\(U_\infty\), using the crude monomial bounds.

All \(y_\nu\) can be divided by the same integer
\[
     G=\prod_{p\in\mathcal S}
              p^{\max(0,\lfloor -U_pT/\log p\rfloor)}.
\]
This follows from \eqref{eq:estimated-vectors}, with the
maximum norm on \(p\)-adic vectors. Since
\(\log G\ge -T\sum_p U_p-O(1)\), the integral quotients satisfy
the real box with exponents \(\sum_v U_v+\delta m\) on the
first \(l\) coordinates and
\(4Cm+\sum_p U_p+\delta m\) on the others.
The former is at most \(-\epsilon m/(4r)\), since
\(\sum_v\mu_v\le-\epsilon m/(2r)\). The latter is at most
\(12Csm\). Choose \(m\) initially so large that
\(\gamma<1/2\) and \(12Cs\gamma<(1-\gamma)\epsilon/(4r)\).
Since \(k-l\le\gamma N\), the sum of the real exponents is
negative. By Lemma~\ref{lem:box} one fixed proper rational
subspace contains every quotient for large \(T\).
A rational row vanishing on that subspace supplies a fixed
nonzero rational polynomial \(F\) in the span of the \(F_j\)
whose derivatives of normalized order at most one all vanish
at the tuple.

For \(t\ge0\), let \(Z_t(F)\) be the multiprojective locus
where all derivatives of normalized order at most \(t\)
vanish. Starting with a component through the tuple in
\(Z_1(F)\), choose successively containing components at
\(1-\eta,1-2\eta,\ldots,1-(D+1)\eta\).
The loci are nested, and with \(D+1\) inclusions in dimension
\(D\) some consecutive components agree.
By Evertse's form of Faltings' product theorem
\cite[Theorem 1]{ev}, the common component is a product
of subvarieties of the projective factors. The degree ratios
are at least \((mD/\eta)^D\) as required. The component is
proper since \(F\ne0\) and it lies in the zero locus of \(F\).
Thus at least one of its factor projections is proper.
Take the union of all such proper factor projections, over
the finitely many components, adjacent levels and discrete
choices. This is a proper closed algebraic subset of
\(\mathbb P^{r-1}\), and it gives \(Z_B\).
\end{proof}

\section{Repeated blocks and subword complexity}

Fix \(\xi=e^\rho\) as in Theorem~\ref{thm:main}. It is
transcendental by the Hermite--Lindemann theorem. The box
estimate also shows that, for all sufficiently large integers
\(q>0\) and all \(a\in\Z\),
\begin{equation}\label{eq:irr}
                          \abs{\xi-a/q}>q^{-3}.
\end{equation}
Indeed the two forms \(X_1,\xi X_1-X_2\) are of the form in
Lemma~\ref{lem:box}. A violation for \(x=(q,a)\) at
\(T=\log q\) has exponents \(1,-2\). All such pairs for large
\(q\) lie on one rational line, whose rational slope cannot
converge to \(\xi\).
The transcendence needed here can also be recovered from the
lemma. If a relation in distinct powers of \(\xi\) existed,
retain only its nonzero coefficients. In this case the block
exponents in the proof are distinct, so the chosen split \(S\)
is a nonzero coordinate subspace. Complete the relation form
by rational row combinations of the same exponential scalings.
Its zero value allows a negative exponent of arbitrarily large
modulus, with exponent \(2\) on each other row. Apply the box
proof to large integer dilates of the coefficient vector.
These dilates cannot be in \(S^\perp\) since all retained
coefficients are nonzero.

Fix \(C\ge1\). Let \(\mathcal D_C\) consist of lengths \(n\)
for which equal length-\(n\) words begin at positions \(u+1\)
and \(u+v+1\), where \(u\ge0\), \(v\ge1\) and \(V=u+v\le Cn\).
If \(a=\lfloor b^V\xi\rfloor-\lfloor b^u\xi\rfloor\),
equality of the words gives
\begin{equation}\label{eq:repeat}
                      \abs{(b^V-b^u)\xi-a}\le b^{-n}.
\end{equation}
The denominators \(b^V-b^u\) must tend to infinity with \(n\)
by irrationality. By \eqref{eq:irr}, eventually \(V\ge n/2\).
We show there are \(m',R'\), depending on \(b,\xi,C\),
such that at every fixed \(B>1\), for all sufficiently
large \(N\), no \(m'\) elements of \(\mathcal D_C\) in
\([N,BN]\) have successive ratios at least \(R'\).

Use primes dividing \(b\) and real forms
\[
        X_1,\quad X_2,\quad \xi(X_1-X_2)-X_3
\]
on \(x=(b^V,b^u,a)\). Their matrix is of the form in
Lemma~\ref{lem:box}, as its rows are those of
\(\diag(1,1,\xi) C_2\diag(1,1,\xi^{-1})\) for a
rational invertible \(C_2\). Put \(h=V\log b+\log K\)
with \(K>\abs{\xi}+2\). Then \(\norm{x}_\infty\le e^h\),
and the finite-place contribution cancels the two powers
of \(b\), so \(\Pi(x)\le b^{-n}\le e^{-h/(3C)}\) eventually.
Along a sequence with \(v\to\infty\) these projective points
escape every fixed proper algebraic subset over
\(\overline{\Q}\). To see this, for any nonzero homogeneous
polynomial vanishing on a proposed exceptional subset,
factor out its largest power of \(X_2\).
The remaining polynomial evaluated at
\((1,b^{-v},a/b^V)\) tends to its nonzero value at
\((1,0,\xi)\). Transcendence of \(\xi\) gives the nonzero value.
\(X_2\ne0\) on every point under consideration.

For bounded \(v\) instead take \(y=(b^V-b^u,a)\) and use
the real forms \(Y_1,\xi Y_1-Y_2\).
Now \(\prod_{p\mid b}\abs{b^V-b^u}_p=b^{-u}\),
giving \(\Pi(y)\le b^{v-n}\le e^{-h/(3C)}\) eventually.
The projective points escape each proper closed subset of
\(\mathbb P^1_{\overline{\Q}}\) since their slopes tend to
an irrational number and their slopes are rational.

Use Proposition~\ref{prop:scales} for both systems with
\(\epsilon=1/(3C)\), yielding \(m_2,R_2\) and \(m_3,R_3\).
Take \(m'=m_2+m_3\) and \(R'\) large relative to
\(C\max(R_2,R_3)\), so that the comparison
\(n/2\le V\le Cn\) ensures the required separation of heights.
If the assertion fails, take tuples of \(m'\) lengths
with \(N\to\infty\), and choose witnesses for each length.
Pass to a subsequence in which in each slot \(v\) is
bounded or tends to infinity. At least \(m_2\) slots are
of the bounded type or at least \(m_3\) are of the
unbounded type. In either case the corresponding logarithmic
heights are in the bounded ratio window required by the
proposition, with its \(B\)-parameter enlarged by a constant
depending on \(C\). Every point eventually avoids its fixed
exceptional set. This is a contradiction.

By greedily selecting lengths of successive ratios at
least \(R'\), one covers \(\mathcal D_C\cap[N,BN]\)
by at most \(m'-1\) multiplicative intervals of ratio \(R'\)
for all large \(N\) at fixed \(B\).
Its harmonic mass in the window is therefore at most
\((m'-1)(1+\log R')\), independently of \(B\).
Partition the large integers into successive windows of
ratio \(B\), and then send \(B\) to infinity. This proves
that \(\mathcal D_C\) has logarithmic density zero.

If \(p_b(n,\xi)\le Cn\), two blocks among the first
\(\lfloor Cn\rfloor+1\) starting positions agree, so
\(n\in\mathcal D_C\).
For integer \(j\) choose increasing thresholds \(N_j\to\infty\)
such that for \(X\ge N_j\) the harmonic sum of
\(\mathcal D_j\) up to \(X\) is at most \(\log X/j\).
Remove the sets \(\mathcal D_j\cap[N_j,N_{j+1})\).
For \(N_j\le X<N_{j+1}\), all removed lengths up to \(X\)
lie in \(\mathcal D_j\) by monotonicity. Thus the removed set
has logarithmic density zero, and outside it the normalized
complexity tends to infinity.

Finally a \(k\)-automatic word has \(p(n)=O(n)\).
To see this for a finite automaton reading the most significant
digit first, arrange that leading zeros are ignored by adding
an initial state if needed. Each aligned block of length
\(k^s\) is determined by the state reached after the prefix for
its block index. For \(n\le k^s<kn\), any length-\(n\) factor
is specified by its offset and at most two such block types.
There are \(O(k^s)\) choices. Reversing input convention
gives the same class by closure of regular languages under
reversal applied to each output fiber. This proves the
automaticity assertion.

\section{Extension using the broader box theorem}\label{sec:extension}

Let \(L\subset\R\) be the field generated over \(\Q\) by
\(g(1)\) for all broad Siegel \(E\)-functions \(g\) with
rational Taylor coefficients. Appendix~\ref{app:box} gives
the proposed box theorem over \(L\), extending the conclusion
of Lemma~\ref{lem:box} to every \(A\in\GL_k(L)\) with fixed
exponents of negative sum.

We first record how to apply Proposition~\ref{prop:scales} when
the real matrix has entries in a finite real extension of a
field \(L_0\) satisfying the box theorem for every
\(A\in\GL_k(L_0)\). Keep the same weights and the finite-place
coordinate conditions. Expand each exceptional real coefficient
condition in an \(L_0\)-basis of the extension. Each costs at
most the extension degree in equations over \(L_0\).
Choose a basis over \(L_0\) of the solution space and extend it
to an invertible coefficient matrix over \(L_0\). This gives
the required matrix for the final box argument. In the bound
for \(\gamma\), replace \(s\) by the number of finite places
plus the extension degree and choose \(m\) accordingly.
The remaining proof uses the assumed box theorem for \(L_0\).

\begin{corollary}
\label{cor:evalues}
Let \(\xi\) be real and irrational and algebraic over the
field generated by values of broad \(E\)-functions at algebraic
points. In every integer base \(b\ge2\),
\(p_b(n,\xi)/n\) tends to infinity outside a set of
logarithmic density zero. Its digit sequence is not automatic
in any integer input base.
\end{corollary}

\begin{proof}
First each broad \(E\)-value belongs to an algebraic extension
of \(L\) inside \(\C\). Rescale the argument to \(1\) and
put the coefficients in a number field \(K\).
The rational coordinate series in a basis of \(K\) are
fixed algebraic linear combinations of the conjugate series
by the trace pairing. They satisfy the broad growth
conditions, and a differential equation over \(\Q(z)\)
follows by extracting a nonzero rational component of
an equation over \(\overline{\Q}(z)\) after clearing denominators.
Thus the original value belongs to \(KL\).
In particular \(L(\xi)/L\) is a finite extension inside \(\R\).

The two real matrices used in the digit argument have entries
in \(L(\xi)\), so the extension of Proposition~\ref{prop:scales}
just described applies to them.

For clarity, the assumption also gives a finite irrationality
exponent for \(\xi\).
For rationally independent \(\theta_1,\ldots,\theta_t\in L\)
one has
\(\abs{\sum_{j=1}^t z_j\theta_j}\gg\norm z_\infty^{-t}\)
for nonzero \(z\in\Z^t\). Complete the form to a basis with
coordinate forms and apply the box theorem with weights
\((-t,1,\ldots,1)\). All large vectors violating the estimate
with constant one lie in a fixed proper rational subspace.
On an integral basis of its lattice the new coefficients
are still rationally independent, and the new coordinate
height is \(O(\norm z_\infty)\). Induction on dimension,
starting with \(t=1\), gives the estimate there too, and
finitely many remaining heights are absorbed in the constant.
Now homogenize the minimal polynomial of \(\xi\) over \(L\)
of degree \(d\) and write its coefficients in a rational
basis of their span of dimension \(t\). On \((a,q)\) with
\(\abs a\ll q\), clearing fixed denominators makes the new
coefficient vector integral of height \(O(q^d)\).
The value is nonzero by irreducibility and irrationality, so
its absolute value is \(\gg q^{-dt}\). Factoring off the root
\(\xi\) gives an upper bound \(O(q^d\abs{\xi-a/q})\)
for \(a/q\) near \(\xi\). Thus \(\xi\) has finite irrationality
exponent, as needed for the comparison \(V\gg n\) in the
block argument.

For transcendental \(\xi\), the escape and density arguments
of Section 4 apply without further changes. For algebraic
irrational \(\xi\), the stronger divergence at all lengths
is the theorem of Adamczewski and Bugeaud \cite{ab}.
\end{proof}

\begin{corollary}\label{cor:indep}
Every irrational automatic real number is transcendental over the
field generated by all broad \(E\)-values at algebraic points,
allowing algebraic Taylor coefficients. In particular it is
transcendental over \(\Q(e)\), and \(e\) and the Thue--Morse constant
are algebraically independent over \(\Q\).
\end{corollary}

\begin{proof}
If an irrational number is automatic, some base-\(b\) digit
sequence has linear subword complexity. Corollary~\ref{cor:evalues}
therefore makes it transcendental over the field of all broad
\(E\)-values, which contains \(\Q(e)\).

For the Thue--Morse constant
\(\tau=\sum_{n\ge0}t_n2^{-n-1}\), take \(t_n\) to be the
parity of the sum of binary digits of \(n\). This word is
\(2\)-automatic by a two-state parity automaton. It is
aperiodic even on a tail. An eventual period \(d>0\) would
give \(t_{2^h-d}=t_{2^h}=1\) for all large \(h\), whereas the
\(h\)-bit representation of \(2^h-d=(2^h-1)-(d-1)\)
is the complement of the padded representation of \(d-1\).
Its parity alternates as \(h\) increases. Thus \(\tau\) is
irrational and transcendental over \(\Q(e)\). Since \(e\) is
transcendental over \(\Q\), evaluation at \(e\) leaves a nonzero
polynomial relation over \(\Q\) nonzero as a polynomial in its
second variable. Such a relation would make \(\tau\) algebraic
over \(\Q(e)\), a contradiction.
\end{proof}

\section{Simultaneous approximation and extremal numbers}\label{sec:extremal}

For a real number \(\xi\), let \(\widehat\lambda_2(\xi)\) be
the supremum of the real \(\lambda\) for which, at every
sufficiently large real \(X\), there exist integers \(q,p,s\)
with
\begin{equation}\label{eq:uniform-sim}
  1\le q\le X,\qquad
  \max\{\abs{q\xi-p},\abs{q\xi^2-s}\}\le X^{-\lambda}.
\end{equation}
We will apply the separated-scales proposition at the real
place alone. For the independence over \(\Q(e)\) the
required box theorem follows directly from
Lemma~\ref{lem:box}, as follows.

\begin{lemma}\label{lem:eshifts}
The box conclusion holds for every \(A\in\GL_k(\Q(e))\)
and fixed exponents of negative sum.
\end{lemma}

\begin{proof}
Clear a common denominator to write \(P(e)=D(e)A\) with
\(D(e)\ne0\) and \(P(Z)=\sum_{j=0}^d P_j Z^j\) a rational
matrix polynomial. Its determinant is a nonzero polynomial.
Repeat the integer input \(x\) in \(M+d\) successive blocks
and scale block \(j\) by \(e^j\), for \(0\le j<M+d\).
On the scaled blocks \(Y_j\), use the \(Mk\) rational rows
with outputs \(\sum_{j=0}^d P_jY_{\ell+j}\) for
\(0\le\ell<M\). These rows are independent: a relation
would give \(R(Z)P(Z)=0\) for a polynomial row \(R\) of
degree less than \(M\). Complete them with \(dk\) coordinate
rows. The outputs on the repeated input are \(e^\ell D(e)Ax\)
in the first \(M\) groups; the added rows have size
\(O_M(e^{\beta_{\max}T})\) by invertibility of \(A\).
Choose a fixed positive slack \(\delta\) with
\(\sum_j(\beta_j+\delta)<0\), then fix \(M\) large enough
that \(M\sum_j(\beta_j+\delta)+dk(\beta_{\max}+\delta)<0\).

Apply Lemma~\ref{lem:box} to this rational row mixture of
exponential column scalings. Its proof supplies an
exceptional subspace of the form \(S^\perp\) for a nonzero
rational \(S\) split by equal-exponent blocks. The blocks
here are the individual \(j\)-blocks. Some nonzero vector
of \(S\) is supported in a single block. Orthogonality to
that vector therefore imposes one nonzero rational linear
condition on \(x\) itself, uniformly in \(T\).
\end{proof}

One can also use Lemma~\ref{lem:eshifts} directly in the
digit argument of Section~\ref{sec:extension} for irrational
elements algebraic over \(\Q(e)\). It gives the same
finite irrationality exponent argument and permits the same
finite-extension coefficient systems. This proves the
\(\Q(e)\) and Thue--Morse assertions of Corollary~\ref{cor:indep}
using the real exponential Pad\'e construction and the
product theorem.

\begin{theorem}\label{thm:conic}
Let \(L_0\subset\R\) be a field satisfying the box theorem for all
invertible matrices over \(L_0\). If \(\xi\in\R\) is transcendental
over \(\Q\) and algebraic over \(L_0\), then
\(\widehat\lambda_2(\xi)=1/2\).
\end{theorem}

\begin{proof}
For the lower bound, place the \(N^2+1\) pairs of fractional
parts of \(j(\xi,\xi^2)\), \(0\le j\le N^2\), into \(N^2\)
squares of side \(1/N\). With \(N=\lfloor\sqrt X\rfloor\),
two points give the bound \(1/N\) with \(1\le q\le X\).
This implies \(\widehat\lambda_2(\xi)\ge1/2\).

Suppose \eqref{eq:uniform-sim} holds at every large \(X\)
for a fixed \(\lambda>1/2\). Use the external scale \(h\)
given by \(X=e^h/C\), with \(C>2+\abs{\xi}+\xi^2\).
Choose \(0<\epsilon<\min(2\lambda-1,\lambda)\). For large
\(h\) each triple has height at most \(e^h\); the product of
the real forms \(q,\ q\xi-p,\ q\xi^2-s\) is at most
\(X^{1-2\lambda}\le e^{-\epsilon h}\).

If \(qs-p^2\ne0\), these projective triples eventually avoid
any fixed proper algebraic subset of \(\mathbb P^2\) over
\(\overline{\Q}\). Take a nonzero homogeneous polynomial
vanishing on the subset and divide out its largest power
of the conic equation \(QS-P^2\). The quotient polynomial
is nonzero at \((1,\xi,\xi^2)\): substitution
\((Q,P,S)=(1,t,t^2)\) vanishes identically on homogeneous
forms exactly when the form lies in the conic ideal, and
\(\xi\) is transcendental. Since both \(p/q\) and \(s/q\)
converge to their indicated targets, the quotient is eventually
nonzero on the triples. The removed powers are nonzero on
this case by assumption.

If \(qs=p^2\), write \(p/q=b/a\) in lowest terms with \(a>0\).
Integrality of \(s=qb^2/a^2\) forces \(a^2\mid q\), so
\((q,p,s)=d(a^2,ab,b^2)\) with \(d\ge1\) integral.
Use the two forms \(a,\ a\xi-b\) at the \emph{same} scale \(h\).
Their product is \(\abs{q\xi-p}/d\le X^{-\lambda}
\le e^{-\epsilon h}\). Both coordinates have height at most
\(e^h\), since \(a^2\le q\) and \(b^2\le s\).
The rational slopes \(b/a\) tend to the irrational \(\xi\),
so these points eventually avoid each fixed proper algebraic
subset of \(\mathbb P^1\).

Both real systems are invertible over \(L_0(\xi)\), a finite
real extension of \(L_0\). Apply the extension of
Proposition~\ref{prop:scales} from Section~\ref{sec:extension},
with the prime set empty. For the two systems let \(m_i,R_i\)
for \(i=2,3\) be the constants it provides.
Set \(m=m_2+m_3-1\), take \(R>\max(R_2,R_3,1)\), and
fix \(B=R^{m-1}\). The algebraic exceptional sets are fixed
for this \(B\). From the \(m\) successful scales
\(h_j=R^j h_0\), \(0\le j<m\), at least \(m_i\) belong
to one of the two cases. For sufficiently large \(h_0\)
all their points avoid the appropriate exceptional set,
while the external scales are as separated as the proposition
requires and have total ratio at most \(B\). This is a
contradiction. The use of the external scale in the conic
case avoids any need to lower-bound \(a\) in terms of \(X\).
\end{proof}

\begin{corollary}\label{cor:extremal}
If \(\xi\) is transcendental and
\(\widehat\lambda_2(\xi)>1/2\), then \(e\) and \(\xi\)
are algebraically independent. In particular this holds
for each Roy extremal number. Under the broad box argument
of Appendix~\ref{app:box}, every such \(\xi\) is transcendental
over the full field of broad \(E\)-values.
\end{corollary}

\begin{proof}
A nonzero rational polynomial relation between \(e\) and \(\xi\)
would make \(\xi\) algebraic over \(\Q(e)\), since \(e\)
is transcendental. Apply Theorem~\ref{thm:conic} with
Lemma~\ref{lem:eshifts}. For a Roy extremal number, the
uniform bound is attained with a constant at the
exponent \(1/\gamma>1/2\), where
\(\gamma=(1+\sqrt5)/2\); such numbers are transcendental
\cite[p.~362]{roy}. The ordinary exponent definition
without a constant therefore still gives a value above
\(1/2\). For the broader assertion use Theorem~\ref{thm:conic}
with \(L\) from Section~\ref{sec:extension}, since the
field generated by all broad \(E\)-values is algebraic
over \(L\).
\end{proof}

Examples include the continued fraction whose positive partial
quotients form the fixed word of \(1\mapsto12,\ 2\mapsto1\)
starting with \(1\), as well as the characteristic Sturmian
continued fractions of bounded type covered by
Bugeaud and Laurent \cite{bl,roy}.

\appendix
\section{The box argument over rational broad \texorpdfstring{\(E\)}{E}-values}\label{app:box}

We give the companion argument for the more general box estimate.
Here a rational broad \(E\)-function \(g(z)=\sum g_n z^n/n!\)
satisfies a linear differential equation over \(\Q(z)\), and the
logarithms of the maximum coefficient size and of a common
denominator through \(n\) are both \(o(n\log n)\).
For algebraic coefficients the size bound ranges over all conjugates
and the common denominator clears to algebraic integers.
The coefficient bound implies that the series is entire.
Sums, products, derivatives and rational Laurent multiples which
are entire preserve the conditions. In the factorial basis this
follows by binomial convolution and fixed shifts. The common
denominators created by division by a fixed power of \(z\) are
covered by a fixed power of \(\operatorname{lcm}(1,\ldots,n+O(1))\),
whose logarithm is \(O(n)\).

\begin{theorem}[Subspace theorem over rational broad \(E\)-values]
\label{thm:subspace}
Let \(k\ge2\), let \(A\in\GL_k(L)\), and fix \(\epsilon>0\).
All nonzero \(x\in\Z^k\) satisfying
\[
             \prod_{j=1}^k\abs{(Ax)_j}\le \norm{x}_\infty^{-\epsilon}
\]
lie in a finite union of proper rational linear subspaces.
More precisely, for any fixed real \(\beta_1,\ldots,\beta_k\)
of negative sum, one proper rational subspace contains every
integer vector with \(\abs{(Ax)_j}\le e^{\beta_jT}\) for all
\(j\) and some sufficiently large \(T\).
\end{theorem}

Let \(A\in\GL_k(L)\) and \(\sum\beta_j<0\).
The duality calculation in Lemma~\ref{lem:box} reduces the
box estimate to constructing \eqref{eq:dual} for
arbitrary \(B\in\GL_k(L)\) and positive \(a_j\) with sum \(k\).
We use the homogeneous auxiliary-variable and stable-subspace
approach of \cite{cfr}, with weighted ranks for the different
orders imposed on the row blocks.

\paragraph{The auxiliary differential system.}
Clear the entries of \(B\) by one common factor from the
ring of rational broad \(E\)-values. This fixed factor is
absorbed by reducing the slack in \eqref{eq:dual}.
The entries now have the form
\[
        B_{ji}=c_{ji} f(1),\qquad \partial f=S(z)f,\qquad
              \partial=z^b d/dz,\quad b\ge0 ,
\]
where the \(c_{ji}\) are rational rows, \(S\) is polynomial
and \(f\) is a column of rational broad \(E\)-functions.
To justify this system, take the first \(u\) derivatives of
each nonzero function on the cleared list, starting with order
zero, where \(u\) is its minimal differential order. They are
independent over \(\overline{\Q}(z)\), since one can clear
denominators and expand a dependence in a number field basis.
Lepetit's desingularization theorem \cite[Theorems 12 and 13]{lep}
puts the derivative column in the polynomial span of a column
satisfying a Laurent polynomial system over \(\overline{\Q}\).
Thus the Laurent span of all derivatives of the original list
is contained in a finitely generated Laurent module and is itself
finitely generated. A finite list of derivatives generating it
also generates over \(\Q[z,z^{-1}]\), by taking the \(1\)-component
in a rational basis of the finite coefficient extension of
each generating expression. This torsion-free module over a
principal ideal domain is free. Multiply its basis by a fixed
power of \(z\) to get entire members. The Laurent basis is
derivative-stable as a module, giving the desired system after
clearing negative powers. Evaluate the Laurent combinations at \(1\).

Put \(R_0=\Q[z]\). For each \(j,i\), introduce a row of variables
\(t_{ji}\) of the length of \(f\) and extend the derivation by
\(\partial t_{ji}=-t_{ji}S\). Let \(\Phi\) be the analytic
matrix at \(1\) with \(\partial\Phi=-\Phi S,\ \Phi(1)=I\).
Its Taylor coefficients there are rational by recursion.
Substitution \(\tau(t_{ji})=c_{ji}\Phi\) is a differential map
to the rational Taylor germs at \(1\).
Let \(D_l\) be the homogeneous piece of degree \(l\) in the
variables modulo the kernel of \(\tau\) in that degree.
It is a finite free \(R_0\)-module, by torsion-freeness.
The ranks \(h_l\) are positive and bounded polynomially in \(l\)
by the monomial count, so for each sufficiently small \(\eta>0\)
some \(l\) has \(h_l/h_{l+1}\ge1-\eta\).
Use \(W=D_l^{\oplus k}\) and the differential maps
\[
       \chi_j(U)=\sum_i(t_{ji}f(z))U_i
\]
to \(D_{l+1}\) extended by entire coefficients.
Multiplication is well defined since \(\tau\) is a ring map,
and \(\partial(t_{ji}f)=0\). On germs at \(1\),
\begin{equation}\label{eq:tau}
            \tau\chi_j(U)=\sum_i B_{ji}\tau(U_i).
\end{equation}
Indeed \(\Phi f=f(1)\). Thus the joint map has zero kernel on
\(W\), by invertibility of \(B\), and over \(\Q(z)\) by clearing
denominators.

\paragraph{Weighted rank and interpolation.}
Reorder the \(a_j\) so \(a_1\ge\cdots\ge a_k>0\).
For a nonzero rational subspace \(T\) of \(\Q(z)\otimes W\),
let \(d_j(T)\) be the joint meromorphic rank of the first \(j\)
maps restricted to it, and set \(d_0(T)=0\).
Write
\[
           e(T)=\sum_j a_j(d_j(T)-d_{j-1}(T)).
\]
This is positive and takes finitely many values, since the
ranks are bounded integers. The full source has
\(e(\Q(z)\otimes W)\le k h_{l+1}\), because each map contributes
at most \(h_{l+1}\) new rows. Among nonzero stable subspaces
maximize \(\dim T/e(T)\), breaking ties by smallest dimension.
Let \(T_*\) be the resulting space, with \(r=\dim T_*\),
\(e_*=e(T_*)\). Then \(r/e_*\ge1-\eta\).
The lattice \(T_*\cap W\) is stable and free. In a fixed
polynomial basis with column matrix \(C_*\), write
\(\nabla=\partial+A_0(z)\) for its derivation and \(\Psi_j\)
for \(\chi_j C_*\) in a fixed basis of the target.
All entries of \(\Psi_j\) are rational broad \(E\)-functions
by the polynomial multiplication tables. For a fixed polynomial
matrix \(A_1(z)\) on the target,
\begin{equation}\label{eq:intertwine}
              \Psi_j\nabla P=(\partial+A_1)(\Psi_jP).
\end{equation}

Choose \(\kappa<r/e_*\) close to \(r/e_*\) and strictly above
every slope of a proper nonzero stable subspace of \(T_*\).
For large \(M\), impose vanishing order \(J_j=\lfloor a_j\kappa M\rfloor\)
on the product of certain rows of \(\Psi_j\) with
\(P=\sum_{u<M}p_u z^u/u!\). Select the rows greedily in block
order by each meromorphic rank increase. The number selected
in block \(j\) is \(d_j(T_*)-d_{j-1}(T_*)\), so at most
\(\kappa e_*M<rM\) equations are imposed. With \(Z=M^M\) the
factorial-basis product and broad coefficient bounds give
integer equation coefficients bounded by \(Z^{o(1)}\) after
clearing a common denominator. The pigeonhole argument of
Lemma~\ref{lem:box} gives a nonzero integral solution with
\(\max_u\norm{p_u}\le Z^{o(1)}\).
Each omitted row is a fixed meromorphic combination of earlier
rows, with bounded pole order at zero. Since earlier target
orders are at least as large, the order of \(\Psi_jP\) is
at least \(J_j-O(1)\). After division by factorials and summing
the Taylor tail, Stirling's formula then gives
\begin{equation}\label{eq:broad-tail}
                     \sup_{\abs z\le R_1}\norm{\Psi_jP}
                           \le Z^{-\kappa a_j+o(1)}
\end{equation}
on every fixed disk of radius \(R_1\). More explicitly the
factorial-basis coefficient at index \(v\) is bounded by
\(Z^{o(1)}\exp(O(v)+o(v\log v))\), and the first
\(J_j-O(1)\) coefficients vanish.

\paragraph{Uniformity for the span of the derivatives.}
We use that a rational subspace stable under \(\nabla\) has
a polynomial basis of bounded degree, uniformly in the subspace.
Indeed on an ordinary disk around \(1\) the plane is the
image of a constant plane under a fundamental matrix for
\(\nabla\). This follows by applying its inverse to a
rational frame and using stability. The Grassmannian
coordinate ratios are consequently ratios of two elements in
the fixed complex linear span of the relevant minors of the
fundamental matrix. When such a ratio is rational, its degree
is bounded uniformly. To see this, choose a basis over \(\C(z)\)
of the rational span of the finitely many minors and clear a
single polynomial denominator in all their coordinate vectors.
Then a rational ratio equals the ratio of two corresponding
polynomial coordinates, wherever the denominator coordinate
is nonzero. For a rational plane over \(\Q(z)\) the degrees
do not change on extending coefficients. A Grassmannian
coordinate chart thus gives a rational frame whose denominators
can be cleared with uniformly bounded degrees.

Let \(P_s=\nabla^sP\). Their rational span \(T\) is stable.
If its dimension is \(h\), the first \(h\) columns are a basis,
since the first dependence makes the preceding span stable.
Write \((P_0,\ldots,P_{h-1})=U T_0\) with \(U\) a bounded-degree
polynomial frame and \(T_0\) invertible rational.
Its entries have bounded pole order at zero, by inversion
of a nonzero \(h\)-minor of \(U\).
By \eqref{eq:intertwine}, each entry of
\(\Psi_j(P_0,\ldots,P_{h-1})\) has order at least \(J_j-O(1)\).
Take greedy independent rows of the stacked \(\Psi_j U\)
and complete them by constant coordinate rows to a square
matrix. Its determinant is a nonzero minor up to sign and
has uniformly bounded order at zero. In fact all these
minors lie in a fixed finite-dimensional space of bounded-degree
polynomial multiples of minors of the stacked \(\Psi_j\).
The order at zero of a nonzero element of that space is
uniformly bounded by finite dimensionality.
Taking determinants after multiplying the square matrix by
\(T_0\) shows \(\ord_0\det T_0\ge\kappa M e(T)-O(1)\).
The same bound holds for any nonzero maximal minor of
\((P_0,\ldots,P_{h-1})\). Its degree is at most \(hM+O(1)\),
so \(\kappa e(T)M\le hM+O(1)\).
The choice of \(\kappa\) and the finite set of slopes then
force \(T=T_*\) for large \(M\).
The nonzero determinant \(D_P=\det(P_0,\ldots,P_{r-1})\)
therefore satisfies
\[
                  k_0:=\ord_1 D_P\le(r-\kappa e_*)M+O(1).
\]

\paragraph{Evaluation and duality.}
The determinant differentiation argument in Lemma~\ref{lem:box}
shows that \(P_s(1)\) span \(\Q^r\) for \(0\le s<r+k_0\).
Let \(v_s=(\tau((C_*P_s)_i)(1))_{i=1}^k\).
These vectors span a fixed rational subspace \(V\), the
image of the rational evaluation map on coefficient columns
at \(1\). This image is nonzero. Otherwise every member of
the stable lattice \(T_*\cap W\) and all its iterated
derivatives would have zero evaluation at \(1\).
The point \(1\) is ordinary for \(\partial\), so every
component germ would be identically zero. That contradicts
injectivity of the degree-\(l\) quotient into the germ ring
and the positive dimension of \(T_*\).

Choose an integer \(D_0>0\) clearing the evaluation map and
the coefficients of \(A_0\). Then
\(y_s=D_0^{s+1}(M-1)!v_s\) are integral and span \(V\).
By \eqref{eq:tau}, before these scalar factors \((Bv_s)_j\)
is the \(s\)-fold \(\partial\)-derivative at \(1\) of the
evaluation of \(\Psi_jP\) under \(\tau\).
This evaluation is a fixed analytic row on the target
basis near \(1\), so \eqref{eq:broad-tail} bounds its sup norm.
Cauchy's inequality on \(s\) nested disks with equal radial
losses bounds the differentiation cost by \((C_0s)^s\)
for \(s>0\), since \(z^b\) is bounded on the disks.
Therefore
\[
            \abs{(B y_s)_j}
                   \le Z^{1-\kappa a_j+r-\kappa e_*+o(1)}.
\]
Choose \(\eta\) small, then \(\kappa\) sufficiently close
to \(r/e_*\ge1-\eta\). These exponents are at most
\(1-a_j+\delta/2\), absorbing the fixed common factor
clearing the entries of \(B\). The spacing of the scales
\(Z=M^M\) permits the remaining slack for arbitrary large \(Q\)
as before. This proves \eqref{eq:dual} over \(L\),
and the same integral duality proves the box theorem used
in Corollary~\ref{cor:evalues}.

To deduce the product assertion of Theorem~\ref{thm:subspace},
put \(H=\norm{x}_\infty\) and take \(H\) large. The normalized
logarithms \(\log\abs{(Ax)_j}/\log H\) are at most \(2\) and
have sum at most \(-\epsilon\). Replace values below
\(-2k-\epsilon\), including \(-\infty\), by that lower cutoff.
If any value is changed then that value together with the remaining
upper bounds still gives a sum at most \(-\epsilon\).
Round each logarithm upward to a fixed grid of step less than
\(\epsilon/(2k)\). The exponents now belong to a finite set of
arrays of negative sum. With \(T=\log H\), apply the box conclusion
to each array. The finitely many nonzero vectors of bounded height
are covered by their rational lines, which are proper since \(k\ge2\).

\end{document}